\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,enumitem,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\definecolor{marine}{HTML}{12304B}\definecolor{teal}{HTML}{096359}\definecolor{rust}{HTML}{934526}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Lie projectors and effective twists on abelian varieties},pdfauthor={Aditya Bhattad},
  pdfsubject={A weaker codimension-two input for the Hodge tensor reduction, and a classification of abelian domination with CM coefficients}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{marine}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -1ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}{1.5ex plus .5ex minus .2ex}{-.8em}{\normalfont\bfseries\color{teal}}}
\makeatother
\newcommand{\parthead}[2]{\par\bigskip\pdfbookmark[0]{Part #1. #2}{part#1}{\sffamily\bfseries\color{teal}PART #1\par}\vspace{2pt}{\LARGE\bfseries\color{marine}#2\par}\vspace{4pt}{\color{teal}\hrule height .7pt}\vspace{6pt}}
\setlist{itemsep=.25em,topsep=.2em,leftmargin=1.7em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Lie}{\operatorname{Lie}}\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\GL}{\operatorname{GL}}\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SU}{\operatorname{SU}}\newcommand{\SO}{\operatorname{SO}}\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\MT}{\operatorname{MT}}\newcommand{\Hg}{\operatorname{Hg}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\fs}{\mathfrak s}\newcommand{\ff}{\mathfrak f}\newcommand{\fg}{\mathfrak g}
\newcommand{\so}{\mathfrak{so}}\newcommand{\sll}{\mathfrak{sl}}
\newcommand{\HC}{\mathrm{HC}_{\mathrm{ab}}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Gam}{\Gamma}
\newcommand{\cM}{\mathcal M}\newcommand{\cT}{\mathcal T}\newcommand{\cS}{\mathcal S}

\newcommand{\eps}{\varepsilon}\newcommand{\vphi}{\varphi}

\newcommand{\Drr}{D^{\mathrm R}}\newcommand{\Dhh}{D^{\mathrm H}}
\newcommand{\bigw}{\textstyle\bigwedge}
\newcommand{\repourl}{https://github.com/pissedmf/lie-projectors-effective-twists}
\newcommand{\note}[1]{\texttt{#1}}
\newcommand{\src}[2]{\href{\repourl/blob/main/#1}{\texttt{#2}}}
\newcommand{\Hseven}[1]{\cite[\S#1]{H07}}

\begin{document}
\thispagestyle{plain}
{\color{marine}\huge\bfseries Lie projectors and effective twists\\[2pt] on abelian varieties\par}
\medskip
{\color{teal}\large A weaker codimension-two input for the Hodge tensor reduction,\\ and a classification of abelian domination with CM coefficients\par}
\medskip
{\sffamily\bfseries Aditya Bhattad}\enspace {\small\sffamily \quad$\cdot$\quad 4 January 2027 \quad$\cdot$\quad \href{\repourl}{code and source notes}}\par
\smallskip
{\small\sffamily\color{teal}Research, exposition and Lean formalization by Grok 5 in Grok Build}

\begin{abstract}\noindent
An unpublished note distributed with this paper reduces the Hodge conjecture for all complex abelian varieties to codimension-two classes on products of four first cohomologies together with split Weil classes. Its main tool is a supply of auxiliary weight-one structures attached to a fixed derived Mumford--Tate group. We use that tool twice. First, the codimension-two input can be replaced by a single canonical class, the projector onto the derived Lie algebra, on very general members of two families of simple abelian varieties; without passage through such families the replacement is impossible by tensor operations. Second, we determine exactly when every effective Tate twist of every Hodge structure in the cohomology of $A^r\times C$, for $C$ any CM abelian variety, occurs in the cohomology of an abelian variety. The criterion combines a local condition on each simple factor with perfection of a graph recording which factors vary simultaneously. In these cases the ordinary Hodge conjecture for abelian varieties implies the generalized one. The smallest failures occur on abelian sixfolds. An accompanying Lean development checks the combinatorial content of the classification and several algebraic steps of the first part.
\end{abstract}

\section{Introduction}

\subsection{Background}

Let $A$ be a complex abelian variety with Mumford--Tate group $M=\MT(A)$. The rational Hodge conjecture on all powers of $A$ is equivalent to the statement that the algebraic subgroup $G\subset\GL(H^1(A))$ fixing all algebraic tensors equals $M$. The unpublished note \cite{H07}, distributed with this paper and cited below as H07, argues that two universal inputs suffice for all $A$ at once: algebraicity of Hodge classes in codimension two ($\mathsf Q$) and of split Weil classes over every CM field ($\mathsf W$). The proof embeds $A$ in a larger product built from \emph{lifts}: for each admissible representation of the simply connected cover of $M^{\der}$ over a CM splitting field, one manufactures an abelian variety on which that group acts in the same way. Four-term comparison tensors then transfer information between lifts, and Weil classes pin down determinants.

H07 grew out of an earlier test asking only for the projectors onto the simple ideals of $\Lie M^{\der}$. Its \S18 leaves open whether the total projector $q$, summed over all ideals, can take the place of $\mathsf Q$.

The same lifts bear on an older question. Grothendieck's generalized Hodge conjecture \cite{Groth} for a variety $X$ follows from the ordinary conjecture once each Hodge substructure of $H^*(X)$, twisted down to its smallest effective weight, is found in the cohomology of some smooth projective variety. Abdulali determined for several classes of abelian varieties whether abelian varieties can serve as such sources \cite{Ab97,Ab02,Ab05,Ab12,Ab15}, and expected that for most others they cannot \cite[\S9]{Ab16}. Recent work computes the resulting degree gap in specific unitary families \cite{Jiang2} and studies the closely related cost of generating Hodge tensors with auxiliary abelian varieties \cite{Jiang1,Huang}.

\subsection{Results}

\begin{itemize}
\item \textbf{One projector suffices} (Theorem~\ref{thm:proj}). Assume $\mathsf W$. If $q_B$ is algebraic for very general $B$ in a family of tensor-product type and a family of half-spin type, each $B$ being simple, then the Hodge conjecture holds for all abelian varieties. The extraction of comparison tensors from $q_B$ at special points adapts constructions in the notes \cite{gen08,split08}.
\item \textbf{Necessity of moving between families} (Proposition~\ref{prop:nospec}). On fixed fibres, all projectors, all determinants and all CM classes together can fail to generate a four-term comparison between two lifts of one $\sll_2$.
\item \textbf{Classification of stable domination} (Theorems~\ref{thm:local} and~\ref{thm:main}). Say $A$ is stably dominated if for all $r$ and all CM abelian varieties $C$, every maximal effective twist arising from $H^*(A^r\times C)$ occurs in abelian cohomology. This holds if and only if each simple factor of $M^{\der}$ admits lossless generation by weight-one representations (this holds for symplectic and spin types and for unitary types with extreme or nearly balanced signatures), the graph joining pairs of factors active at a common embedding is perfect, and every clique of this graph is active at one common embedding.
\item \textbf{Examples and low dimension} (\S\ref{sec:global}). A PEL sixfold with multiplication by a sextic CM field carries in $H^6$ a structure of level four that needs degree six on any abelian variety. No such example exists in dimension below six (Corollary~\ref{cor:five}).
\item \textbf{Variants} (\S\ref{sec:variants}). Over a fixed CM field one extra unitary configuration is allowed. Without CM factors we settle the cases of exact factors, of a single unitary factor, and of products of type III.
\item \textbf{Seeds} (\S\ref{sec:seeds}). When domination fails, finitely many non-abelian sources per fixed CM field would restore the generalized Hodge conjecture, given the ordinary one. Some of these sources must involve several factors at once.
\item \textbf{Formalization} (\S\ref{sec:formal}). The classification and its variants are checked in Lean~4 inside a combinatorial model of weights, fillings and letters.
\end{itemize}

\subsection{Method}

Both parts rest on the observation that, once arbitrary CM twists are admitted, an irreducible constituent of cohomology is described by a highest weight $\lambda$ of $M^{\der}$ and, at each embedding of a splitting field, the position of its Hodge interval inside $[0,N]$. Any occurrence of such a constituent in $H^N$ of an arbitrary abelian variety can be reproduced from $N$ lifts (Lemma~\ref{lem:univ}). Deciding occurrence becomes a packing problem: choose for each factor a multiset of minuscule representations generating its component of $\lambda$, and distribute them among $N$ slots so that no slot holds two factors active at the same embedding.

\subsection{Status}

This paper extends H07 and relies on its constructions. Part I is conditional on $\mathsf W$ and on the existence of the projector classes; neither is proved here. The classification in Part II is unconditional, being a statement about Hodge structures; its consequences for the generalized Hodge conjecture assume the ordinary conjecture. We make no claim of priority and none of solving the Hodge conjecture. Section~\ref{sec:formal} describes which steps have been checked in Lean and records how this paper was produced.

\section{Setup recalled from H07}\label{sec:setup}

All abelian varieties are over $\C$ and cohomology is rational Betti cohomology. We write $\HC$ for the rational Hodge conjecture on all complex abelian varieties, products included. References to H07 use its section numbers; the page numbers printed in that note are one higher.

\subsection{Groups and places}

Let $A$ be an abelian variety, $V=H^1(A,\Q)$, and $M=\MT(A)$. Let $S\to M^{\der}$ be the simply connected cover and $\fs=\Lie S$. Fix a finite Galois CM field $E\subset\C$ splitting $M$ and $S$ \Hseven{3}, and put $\Sigma=\Gal(E/\Q)$ with complex conjugation $\iota$. Over $E$ we have $S_E=\prod_{i\in I}S_i$ with absolutely simple factors, and $\fs_E=\bigoplus_i\fs_i$.

The Hodge cocharacter $\mu(t)=h(t,1)$ acts on $H^{p,q}$ through $t^p$. Its image in $S^{\mathrm{ad}}$ lifts to a fractional cocharacter $\mu^{\der}$ of $S$, acting with trace zero on every representation. For an $E$-representation $U$ of $S$ and $\sigma\in\Sigma$ write $U_\sigma=U\otimes_{E,\sigma}\C$. Let
\[
u_\sigma(U)=\max \mu^{\der}|_{U_\sigma},\qquad v_\sigma(U)=\min \mu^{\der}|_{U_\sigma},\qquad w_\sigma(U)=u_\sigma(U)-v_\sigma(U)
\]
be the extreme eigenvalues and the \emph{width}. For irreducible $U=V_\lambda$ we also write $u_\sigma(\lambda)$ and so on. Equivalently, transporting the cocharacter back to the fixed group $S_E$ gives a fractional cocharacter $\mu_\sigma$ of $S_E$, and $w_\sigma(\lambda)=\langle\lambda-w_0\lambda,\mu_\sigma^+\rangle$ for its dominant conjugate. Thus $w_\sigma$ is additive on dominant weights and takes values in $\Z_{\ge0}$. Since complex conjugation acts by $-1$ on the characters of a maximal torus compact at infinity, $U_{\iota\sigma}\simeq U_\sigma^\vee$, so $u_{\iota\sigma}=-v_\sigma$ and $w_{\iota\sigma}=w_\sigma$.

The factor $i$ is \emph{active} at $\sigma$ if the $i$-th component of $\mu_\sigma$ is nonzero. Put
\[
P_\sigma=\{i\in I:\ i\text{ is active at }\sigma\},\qquad \Sigma_i=\{\sigma\in\Sigma:\ i\in P_\sigma\}.
\]
Then $P_{\iota\sigma}=P_\sigma$, every $\Sigma_i$ is nonempty, and $w_\sigma(\lambda_i)>0$ whenever $\lambda_i\ne0$ and $\sigma\in\Sigma_i$. We call a pair $\{\sigma,\iota\sigma\}$ a \emph{place}.

\subsection{Admissible weights}

A nonzero dominant weight $\gamma_i$ of $S_i$ is \emph{admissible} if $w_\sigma(\gamma_i)\le1$ for all $\sigma$. Admissible weights are minuscule. The classification \cite[\S10]{Milne}, \cite[Table 4.2]{Pink}, \cite[\S2.3]{Deligne} gives the following list, in which $A_1$ is filed under $C_1$, $B_2$ under $C_2$ and $D_3$ under $A_3$.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}\toprule
Class & Cocharacter at active places & Admissible weights\\\midrule
$C_n$, $n\ge1$ & $\tfrac12(1,\dots,1)$ & standard $\omega_1$\\
extreme $A_{d-1}$, $d\ge3$ & $(p,q)\in\{(1,d-1),(d-1,1)\}$ & all $\omega_k$\\
restricted $A_{d-1}$, $d\ge4$ & some $(p,q)$ with $p,q\ge2$ & $\omega_1,\ \omega_{d-1}$\\
$B_n$, $n\ge3$ & $(1,0,\dots,0)$ & spin $\omega_n$\\
$\Drr_n$, $n\ge4$ & $(1,0,\dots,0)$ & half-spins $\omega_{n-1},\omega_n$\\
$\Dhh_n$, $n\ge4$ & $\tfrac12(1,\dots,1,\pm1)$ & vector $\omega_1$\\\bottomrule
\end{tabular}
\end{center}

Here $(p,q)$ records that the chosen standard representation $U$ of dimension $d=p+q$ has $p$ coordinates of larger eigenvalue. The width of $\omega_k$ is $\min(k,d-k,p,q)$. For $D_4$, exactly two of the three outer nodes have width one at each active place. If two nodes are admissible globally we call the third the vector node and file the factor under $\Drr_4$; if only one is admissible we call it the vector node and file the factor under $\Dhh_4$. In the latter case the cocharacters at different places, written in these coordinates, are $\tfrac12(1,1,1,\pm1)$ with both signs occurring. (If all three nodes carried a cocharacter somewhere, no nonzero weight would be admissible.) No other simple types occur in weight one.

A dominant weight $\gamma=\sum_{i\in J}\gamma_i$ of $S$, with each $\gamma_i$ admissible, is admissible if $|J\cap P_\sigma|\le1$ for all $\sigma$. The empty support $J=\varnothing$ is allowed.

\subsection{Shifts and lifts}

Let $X$ be an $E$-vector space with an $S$-action, absolutely irreducible of highest weight $\lambda$, together with a polarizable Hodge structure of weight $N$ on $\Res_{E/\Q}X$ for which $E$ acts by endomorphisms and the first-index operator on $X_\sigma$ is $\mu^{\der}+c_\sigma(X)$ for a scalar $c_\sigma(X)$. We call $c(X)$ the \emph{shift}. It satisfies $c_\sigma+c_{\iota\sigma}=N$. Every irreducible constituent over $E$ of $H^N(A^r\times C)$, for $C$ of CM type split by $E$, has this form. An $S$-equivariant $E$-linear map between two such objects is a morphism of Hodge structures as soon as the shifts agree at every $\sigma$.

For $N=1$ the shift is the number $a_\sigma(X)$ of \Hseven{4}. Given an admissible $\gamma$, the shift is forced to be $-v_\sigma(\gamma)$ where $w_\sigma(\gamma)=1$ and may be chosen in $\{0,1\}$ elsewhere, subject to $c_\sigma+c_{\iota\sigma}=1$. Each choice is realized in $H^1$ of an abelian variety, and any finite product of such lifts with $A$ has derived Mumford--Tate group equal to the diagonal image of $S$ \Hseven{3}; details are in the supplementary note \src{inputs/algtensor/liftchecker.md}{liftchecker.md}. We call these objects \emph{letters}; letters with $\gamma=0$ are \emph{CM lines}.

Finally, if $B$ is any abelian variety, the projection $\MT(A\times B)\to\MT(A)$ is onto and identifies a unique ideal of $\Lie\MT(A\times B)^{\der}$ with $\fs$, compatibly with cocharacters and Galois action. Every weight of $\fs$ occurring in $H^1(B)$ is therefore admissible \cite[Lemma 2.2]{Jiang1}, \cite[Lemma 3.1]{Huang}.

\parthead{I}{The total Lie projector}
\section{Replacing four-factor Hodge classes by one projector}\label{sec:proj}

For an abelian variety $B$ let $q_B\in\End(\End H^1(B))$ be the projector onto $\Lie\MT(B)^{\der}$ orthogonal for the trace form. It is a single rational Hodge class of codimension two on $B^4$. H07 shows that algebraicity of $q_B$ for products of at most two simple varieties yields every labeled projector $P_i$, and remarks that substituting $q$ for the full codimension-two input $\mathsf Q$ in the main reduction ``would require an additional argument'' \Hseven{18}. This section supplies one. The price is that $q_B$ is required at very general points of two families, so that it can be specialized.

\subsection{Two families and the statement}

Throughout, $F$ is a totally real Galois field and $K=F(\sqrt{-1})$. A \emph{very general} member of a family over a connected marked period domain is one outside the countably many proper loci carrying extra Hodge classes or extra algebraic cycles, as in \Hseven{8}.

\paragraph{The tensor family $\cT(F,I_1,n)$.} Let $\Hom(F,\R)=I_1\sqcup I_2$ with both parts nonempty and let $n\ge4$ be even. Let $\ell_0$ be the CM $K$-line induced from $\Q(\sqrt{-1})$, and call an embedding of $K$ \emph{preferred} if $\ell_0$ is holomorphic there. Fix $s\in F^\times$ negative on $I_1$ and positive on $I_2$, once for each partition. Take $K$-Hermitian spaces
\[
W_1=\tfrac n2\langle1,s\rangle,\qquad W_2=\tfrac n2\langle1,-s\rangle
\]
with the weight-one structures in which positive directions at preferred embeddings are holomorphic. Thus $W_1$ is balanced on $I_1$ and of the type of $\ell_0$ on $I_2$, and conversely for $W_2$. Vary the two periods independently and let $T$ be the abelian variety with
\[
H^1(T)=W_1\otimes_KW_2\otimes_K\ell_0^\vee .
\]
This is the third factor of the mixed family of \Hseven{15}, in the normalization of \cite{gen08}. It has dimension $[F:\Q]\,n^2$.

\paragraph{The spin family $\cS(F,m)$.} For odd $m\ge7$ let $Q_F=\langle1,1,-1,\dots,-1\rangle$ have dimension $2m$. Let $B$ carry one half-spin representation of $\Res_{F/\Q}\Spin(Q_F)$ over $K$, with the period varying over oriented positive planes at every real place \Hseven{7,10}. It has dimension $[F:\Q]\,2^{m-1}$.

In both families the derived group at a very general point is the full product over the real places, each $K$-embedding component is absolutely irreducible, and distinct components are inequivalent. Hence $T$ and $B$ are simple with endomorphism algebra $K$.

\begin{theorem}\label{thm:proj}
Assume the split Weil input $\mathsf W$ of \Hseven{1}. Suppose that for a cofinal set of totally real Galois fields $F$,
\begin{enumerate}[label=(\alph*)]
\item for every partition $I_1\sqcup I_2$ and for infinitely many even $n$, the projector $q_T$ is algebraic at one very general member of $\cT(F,I_1,n)$;
\item for infinitely many odd $m$, the projector $q_B$ is algebraic at one very general member of $\cS(F,m)$.
\end{enumerate}
Then $\HC$ holds.
\end{theorem}

Compared with $\mathsf Q$, the codimension-two input is now one canonical class attached to a single simple abelian variety, with no auxiliary CM factor and no choice among components of a Hodge space. As in H07, $\mathsf W$ supplies the CM case through the Deligne--Andr\'e reduction \cite{MilneDA}; alternatively the CM theorem \cite{OAICM} may be assumed.

\subsection{Preliminaries on the proof}

We work in the rigid semisimple category of algebraic correspondences modulo homological equivalence, with coefficients extended to $k=\Qb$ \Hseven{2}. Images and kernels of algebraic maps split algebraically. By the specialization lemma of \Hseven{8}, the flat tensor $q_T$ or $q_B$ is algebraic at every point of the marked domain. At a special point it projects onto the \emph{ambient} Lie algebra of the family, which contains the derived algebra of that fibre.

Restricting $q$ on both sides to $\End(Y)$ for one $K$-embedding component $Y$ kills all ideals except those acting on $Y$ and returns a nonzero multiple of the local projector. Read in $\End(Y)\otimes\End(Y)$, this is the split Casimir $\Omega_Y=\sum_a\rho(x_a)\otimes\rho(x^a)$ for trace-dual bases.

\subsection{Fusion from the tensor family}

\begin{lemma}\label{lem:fusion}
Under hypothesis (a), every disjoint-support comparison $Z\otimes L\to X\otimes X'$ of \Hseven{12} is algebraic.
\end{lemma}

\begin{proof}
Replace the three non-CM letters by full lifts over $E$ with the same shifts; the identifications are morphisms in degree one. Extend scalars from $E$ to $K=F(\sqrt{-1})$ for an admissible $F$ containing $E^+(\sqrt{b})$, where $E=E^+(\sqrt{-b})$. Assign each real place of $F$ to $I_1$ or $I_2$ by the rule of \Hseven{17}: a place goes to $I_1$ if $X$ is active there, to $I_2$ if $X'$ is active, and otherwise to $I_1$ or $I_2$ according as the bit of $Z$ equals that of $X$ or of $X'$, and to $I_1$ if all three agree. Then $X'$ has the type of $L$ on $I_1$ and $X$ has the type of $L$ on $I_2$.

All tensor products in this paragraph are over $K$. Following \cite{gen08}, let $c_1$ be the CM line of type $\ell_0$ on $I_1$ and of type $L$ on $I_2$, and $c_2$ the CM line of type $L$ on $I_1$ and of type $\ell_0$ on $I_2$, so that $c_1c_2\ell_0^\vee\simeq L$. Put $\widetilde X=X\ell_0c_1^\vee$ and $\widetilde X'=X'\ell_0c_2^\vee$. These have weight one, $\widetilde X$ is purely of type $\ell_0$ on $I_2$ and $\widetilde X'$ purely of type $\ell_0$ on $I_1$.

Embed $\widetilde X\oplus c_2$ isometrically in $W_1$ for large $n$. Give $\widetilde X$ and $c_2$ compatible Hermitian forms and diagonalize. Each diagonal entry $t\in F^\times$ is positive on $I_2$. By weak approximation choose a totally positive $y$ with $x=t-sy$ totally positive. Totally positive elements of $F$ are sums of squares, so $t$ is the value of $h_{W_1}$ on a vector supported on finitely many coordinates. Use disjoint coordinates for different entries and fill the orthogonal complement with CM lines of the types dictated by its signature. This defines a point of the domain of $W_1$. Do the same for $\widetilde X'\oplus c_1\subset W_2$.

At this point $H^1(T)$ contains the four summands
\[
\widetilde X\widetilde X'\ell_0^\vee\simeq Z,\qquad \widetilde Xc_1\ell_0^\vee\simeq X,\qquad c_2\widetilde X'\ell_0^\vee\simeq X',\qquad c_2c_1\ell_0^\vee\simeq L,
\]
and all four identifications, being isomorphisms of weight-one structures, are algebraic.

On one component $Y=W_{1,\sigma}\otimes W_{2,\sigma}$ the split Casimir of $\sll(W_1)\oplus\sll(W_2)$, acting on $Y\otimes Y$, is
\[
\Omega_Y=\frac{\tau_1+\tau_2}{n}-\frac{2}{n^2},
\]
where $\tau_j$ exchanges the $W_j$-factors of the two copies. Indeed $\sum E_{ab}\otimes E_{ba}$ is the exchange, the trace form of $Y$ restricts to $n$ times that of $W_j$, and removing scalars subtracts $1/n^2$ per factor. Compose $\Omega_Y$ with the inclusion of $Z_\sigma\otimes L_\sigma$ and the projection to $X_\sigma\otimes X'_\sigma$. The four blocks occupy the four corners of the decomposition of $Y$ induced by $W_1\supset\widetilde X\oplus c_2$ and $W_2\supset\widetilde X'\oplus c_1$. Going from $(Z,L)$ to $(X,X')$ keeps the $W_1$-coordinates and exchanges the $W_2$-coordinates, so only $\tau_2$ contributes and the composite is $1/n$ times the desired isomorphism. The ordered tensor product on $T^2$ is essential here, since $\tau_1=-\tau_2$ on $\bigw^2Y$.
\end{proof}

By \Hseven{12}, Lemma~\ref{lem:fusion} also gives every comparison $X\otimes L\to X''\otimes L'$ between letters of the same derived type and every pairing of dual types.

\begin{remark}
The identity for $\Omega_Y$ and its compression hold for every $n\ge2$. For $n=2$ the two components over one real place become isomorphic, and $T$ is either a square or a variety with quaternionic multiplication, according to a Brauer class over $F$. We have excluded this case only to keep the description uniform. For $n\ge6$, algebraicity of $q_T$ is equivalent to the existence of one codimension-two class on $T$ outside the span of products of divisors \cite{gen08}.
\end{remark}

\subsection{Spin representations from the spin family}

Let $\Res_{F_0/\Q}H$ be a $\Q$-simple factor of $S$ of class $B_n$ or $\Drr_n$. As in \Hseven{8}, after a totally real extension the vector representation is realized on a quadratic space $(V_0,\mathsf q_0)$, of signature $(2,\dim V_0-2)$ at active places and negative definite elsewhere. Choose an admissible $F$ containing this extension and $E^+$, and an admissible $m$ large enough that
\[
Q_F\simeq V_0\perp\Pi\perp V_1,
\]
where $\Pi$ is a plane, negative definite at active places and positive definite at the others, and $V_1$ is negative definite of dimension at least three. The normalization of \Hseven{11} arranges that the sum is the standard form. Rotate the original positive plane at active places and $\Pi$ at the others. This is a point of $\cS(F,m)$, and the product of the corresponding fibre with $A$ has derived group the image of $S$.

Fix a component $Y=Y_\sigma$. The algebra $\so(\Pi)\oplus\so(V_1)$ acts on $Y$ by Hodge endomorphisms. The derived algebra of its centralizer in $\so(Q_F)$ is $\so(V_0)$, so the projector onto the small ideal acting on $Y$ is algebraic. The restriction of $Y$ contains the spin module of $V_0$, or both half-spin modules, in each eigenspace of $\so(\Pi)$. Compressing to chosen copies gives the simultaneous small projector required in \Hseven{6}.

\begin{lemma}\label{lem:quartic}
Let the small factor have class $\Drr_n$ with $n$ odd. There are four letters $X_1,\dots,X_4$, each of the half-spin type $\omega_n$ or its dual, and a nonzero algebraic tensor on them on which a common scalar $z$ on type $\omega_n$, acting by $z^{-1}$ on the dual type, acts by $z^4$.
\end{lemma}

\begin{proof}
Put $R=\Pi\perp V_1$, of even dimension $2(m-n)$, and write $Y=(X_+\otimes R_+)\oplus(X_-\otimes R_-)$ with $X_\pm$ the half-spins of $V_0$. In both factors of $\Omega_Y$ retain only the block $\Hom(X_-\otimes R_-,X_+\otimes R_+)$. Elements of $\so(V_0)\oplus\so(R)$ preserve the two summands. A bivector $e\wedge f$ with $e\in V_0$, $f\in R$ acts on this block by $\kappa\, c_0(e)\otimes c_R(f)$ for a fixed sign or scalar $\kappa$, where $c_0,c_R$ are Clifford multiplications, and the invariant form on $V_0\otimes R$ is the product form. The retained part of $\Omega_Y$ is therefore a nonzero multiple of
\[
\Bigl(\sum_a c_0(e_a)\otimes c_0(e^a)\Bigr)\otimes\Bigl(\sum_b c_R(f_b)\otimes c_R(f^b)\Bigr).
\]
Both factors are nonzero because Clifford multiplication is injective on vectors. Choose $K$-rational vectors $r_1,r_2\in R_-$ and covectors $r_1',r_2'\in R_+^\vee$, each in an eigenspace of $\so(\Pi)$, on which the second factor evaluates nontrivially. Each defines an inclusion of, or projection onto, a copy of $X_\mp$ inside $Y$ that commutes with $S$ and with the rotation of $\Pi$ at every embedding, hence is algebraic in degree one. The four copies are letters. The compressed tensor lies in $\Hom(X_1\otimes X_2,X_3\otimes X_4)$ with $X_1,X_2$ of type $X_-$ and $X_3,X_4$ of type $X_+$, and equals a nonzero multiple of the first factor. Since $X_-\simeq X_+^\vee$, the scalar $z$ acts on it by $z^4$.
\end{proof}

This is the compression of \cite{gen08,split08}, carried out in the presence of the rotating plane $\Pi$. In the group-theoretic endgame below, the comparisons identify the actions on all letters of type $X_+$ and, through duality, of type $X_-$, so Lemma~\ref{lem:quartic} replaces the tensor in $X^{\otimes2}\otimes X'^{\otimes2}(2)$ of \Hseven{6}.

\subsection{Extreme type A}

\begin{lemma}\label{lem:extreme}
Let $\Res_{F_0/\Q}H$ be a factor of extreme class $A_{d-1}$. Under hypothesis (b), after the normalization of \S\ref{ssec:endgame}, there are letters of every type $\omega_k$, $1\le k<d$, on which the normalized element acts through one element of $\SL_d$.
\end{lemma}

\begin{proof}
Use the construction of \Hseven{13}: over a suitable $F$ the standard representation is a Hermitian space $U$ over a CM quadratic extension of $F$, $V_0$ is the underlying quadratic space, and at active places the cocharacter rotates one complex line. Enlarge to $Q_F=V_0\perp\Pi\perp V_1$ with $\dim V_1\ge4$ even and specialize $q_B$.

Let $g$ be the normalized element. It preserves $Y$ and normalizes $\so(Q_F)\subset\End Y$. The induced automorphism is inner, so $g|_Y=z\,\rho(\tilde g)$ with $\tilde g\in\Spin(Q_F)$ and $z\in k^\times$. Over $k$, $V_0=U\oplus U^\vee$. The grading element of this decomposition, $\so(\Pi)$ and $\so(V_1)$ act by Hodge endomorphisms, so $\tilde g$ commutes with them and its image in $\SO(Q_F)$ is $(a,a^{-t},b,\epsilon)$ with $a\in\GL(U)$, $b\in\SO(\Pi)$, $\epsilon=\pm1$.

Fix one spin sign on $\Pi$. For each $0\le j\le d$ choose a copy of $\bigw^jU$ in $Y$ with that sign; the chirality on $V_1$ is then determined by the parity of $j$. On these copies $g$ acts by $z_j\bigw^ja$, where $z_j$ depends only on $j\bmod2$ and $z_1/z_0=\pm1$: a lift of $(a,a^{-t})$ acts on the exterior algebra by $\bigw a$ times a scalar, $b$ contributes a fixed scalar, and $\pm1$ on $V_1$ contributes a scalar or a fixed multiple of the parity operator. The unknown $z$ is absorbed in $z_0,z_1$. The copies for $j=0$ and $j=d$ are CM lines, on which $g$ is the identity. Hence $z_0=1$, the element $a'=z_1a$ acts on the $j$-th copy by $\bigw^ja'$, and $\det a'=1$.
\end{proof}

\subsection{Endgame}\label{ssec:endgame}

\begin{proof}[Proof of Theorem~\ref{thm:proj}]
Given $A$, form a finite product containing $A$, the letters needed to split each constituent of $V$ into single-factor letters by repeated fusion, one or two reference letters for each factor, the special fibres of $\cT$ and $\cS$ used above, the auxiliary $A_1$ factors of \Hseven{12}, the split Weil companions of \Hseven{5}, and all CM lines involved. Let $G$ be the stabilizer of all algebraic tensors on this product and $g\in G(k)$. As in \Hseven{5}, multiply $g$ by an element of the Mumford--Tate group so that $g$ is the identity on every CM factor and has multiplier one. All comparisons now hold without CM corrections.

For each factor we find $s_i\in S_i(k)$ agreeing with $g$ on its reference letters.
\begin{itemize}
\item $C_n$: the symplectic self-pairing of the standard letter.
\item Restricted $A_{d-1}$: the determinant, from $\mathsf W$.
\item $\Dhh_n$: the symmetric self-pairing and the determinant.
\item Extreme $A_{d-1}$: Lemma~\ref{lem:extreme}.
\item $B_n$, $\Drr_n$: the small projector forces an inner automorphism of $\fs_i$; for $\Drr_4$ both half-spins are included. The remaining scalars lie in $\mu_2$ by self-pairings when the modules are self-dual, and in $\mu_4$ by Lemma~\ref{lem:quartic} for odd $n$. These are exactly the central characters \Hseven{6}.
\end{itemize}
Dividing by $\prod s_i$ and propagating through comparisons and fusions shows that $g$ acts trivially on $V$. Tannakian reconstruction finishes the proof as in \Hseven{6}.
\end{proof}

\begin{remark}[Even spin rank]\label{rem:even}
One may instead use even $m\ge6$. There the half-spin $Y$ is self-dual and, every place being active with shift $\tfrac12$, its invariant form is a divisor class on $B^2$. At a very general point, $q_B$ and this form confine the multiplier-one part of the tensor stabilizer to the image of $\prod_v\Spin(Q_F)$, so every Hodge tensor on every power of $B$ is algebraic and \Hseven{8,9,13} apply verbatim. If the fibre so constructed is isogenous to a square, as happens when the half-spin descends to $F$, one takes $q$ on a simple factor.
\end{remark}

\subsection{Specialization cannot be dropped}

Without transport from other period domains, projectors and determinants together are formally insufficient, even on all abelian varieties simultaneously.

\begin{proposition}\label{prop:nospec}
There exist an abelian variety $A_0$, and for every abelian variety $B$ an involution $\gamma_B$ of $H^1(B)_k$, compatible with subproducts and commuting with $\MT(B)$, with the following properties. Each $\gamma_B$ fixes
\begin{enumerate}[label=(\roman*)]
\item every Hodge tensor of degree two;
\item every tensor lying in a product $\bigotimes_j\End(U_j)$, where the $U_j$ are isotypic components of $H^1(B)_k$, and in particular $q_B$ and all labeled projectors $P_i$;
\item every Hodge tensor on CM abelian varieties;
\item the determinant line of every subspace of $H^1(B)_k$ spanned by irreducible constituents, in particular every Weil class for every CM field acting on $B$.
\end{enumerate}
Nevertheless $\gamma_{A_0}$ moves a Hodge tensor of degree four on $A_0$.
\end{proposition}

\begin{proof}
Let $F_0$ be cyclic totally real of degree three and $H_0$ the norm-one group of a quaternion algebra over $F_0$ split at exactly one real place and split by $E=F_0(\sqrt{-1})$. Take a very general adjoint cocharacter for $\Res_{F_0/\Q}H_0$. Let $X,X''$ be letters over $E$ for the standard representation of one factor $i_0$ whose bits differ at exactly one of the two compact places, and let $A_0$ be the product of the two corresponding abelian varieties and CM varieties carrying lines $L,L'$ for which $X\otimes L\to X''\otimes L'$ is a Hodge isomorphism.

Let $\mathcal O$ be the set of isomorphism classes of the absolute Hodge constituents in the Galois orbit of $X$; it is stable under $U\mapsto U^\vee(-1)$. The class of $X''$ is not in $\mathcal O$: the only constituents in $\mathcal O$ supported on $i_0$ are $X$ and $X^\vee(-1)$, and $X''$ differs from each of them at one compact place. For arbitrary $B$, compute in $\MT(A_0\times B)$ and let $\gamma_B$ act by $-1$ on constituents belonging to $\mathcal O$ and by $1$ on the others. Whether a constituent of $H^1(B)$ lies in $\mathcal O$ does not depend on the ambient product.

Property (i) holds because Hodge maps preserve isotypic components and $\mathcal O$ is stable under duality. Properties (ii) and (iii) are immediate; the derived Lie algebra lies in $\bigoplus_j\End(U_j)$. For (iv), each member of $\mathcal O$ has dimension two. An eigenspace for a field acting by endomorphisms is spanned by irreducible constituents. Finally $\gamma_{A_0}$ acts by $-1$ on the comparison $X\otimes L\to X''\otimes L'$.
\end{proof}

The groups $\Hg(B)\cdot\langle\gamma_B\rangle$ thus define a consistent substitute for algebraic correspondences in which all of (i)--(iv) hold and $\HC$ fails. This is the mechanism behind the residual sign in \Hseven{22}. It is an obstruction to tensor generation on a fixed fibre only. Theorem~\ref{thm:proj} escapes it because the auxiliary $A_1$ factor of \Hseven{12} and the special fibre of $\cT$ import a class from a different domain.

\parthead{II}{Effective Tate twists}
\section{Profiles and their abelian realizations}\label{sec:profiles}

\subsection{The question}

The \emph{level} of a pure Hodge structure $W\ne0$ is $\max\{|p-q|:W^{p,q}\ne0\}$. If $W\subset H^N(X)$ has level $\ell$, then $W((N-\ell)/2)$ is effective of weight $\ell$ and no further positive twist is. Following Abdulali \cite{Ab97,Ab16}, $X$ is \emph{dominated by abelian varieties} if for every irreducible Hodge substructure $W$ of its cohomology this maximal twist is isomorphic to a substructure of $H^\ell(B)$ for some abelian variety $B$. By Grothendieck's observation \cite{Groth}, if moreover the Hodge conjecture holds on $X\times B$, then the generalized Hodge conjecture holds on $X$: a correspondence inducing $H^\ell(B)\to H^N(X)(r)$ has codimension $\dim B+r$, so its image is supported in codimension at least $r$.

\begin{definition}
An abelian variety $A$ is \emph{stably dominated} if $A^r\times C$ is dominated by abelian varieties for every $r\ge0$ and every CM abelian variety $C$.
\end{definition}

Allowing arbitrary CM factors removes all dependence on the centre of $\MT(A)$. What remains is an invariant of $(S,\mu^{\der})$.

\subsection{Profiles}

Let $\Lambda\subset X^*(S_E)$ be the lattice generated by the weights of $V_E$, that is, the character lattice of $M^{\der}$. It contains the root lattice, and every dominant $\lambda\in\Lambda$ is the highest weight of a constituent of some $V^{\otimes j}$.

\begin{definition}\label{def:profile}
A \emph{profile} over $E$ is a triple $\pi=(\lambda,N,\alpha)$ where $\lambda$ is a dominant weight of $S$, $N\in\Z_{\ge0}$ and $\alpha\colon\Sigma\to\Z_{\ge0}$ satisfy
\[
\beta_\sigma:=N-w_\sigma(\lambda)-\alpha_\sigma\ \ge0,\qquad \beta_\sigma=\alpha_{\iota\sigma}\qquad(\sigma\in\Sigma).
\]
We call $\alpha_\sigma$ and $\beta_\sigma$ the lower and upper \emph{slacks}. The profile is \emph{tight} if $\alpha_\sigma=0$ for some $\sigma$. The sum of profiles is $(\lambda+\lambda',N+N',\alpha+\alpha')$.
\end{definition}

An effective object $X$ as in \S\ref{sec:setup} determines a profile by $\alpha_\sigma=c_\sigma(X)+v_\sigma(\lambda)$: the smallest and largest first Hodge indices on $X_\sigma$ are $\alpha_\sigma$ and $N-\beta_\sigma$. Conversely every profile comes from a unique shift function $c_\sigma=\alpha_\sigma-v_\sigma(\lambda)$. The associated rational structure has level $\ell=N-2\min_\sigma\alpha_\sigma$. Sums of profiles correspond to the Cartan component $V_{\lambda+\lambda'}\subset V_\lambda\otimes_EV_{\lambda'}$.

Profiles over $E$ pull back to profiles over any larger Galois CM field $E'$, with slacks constant on the fibres of $\Gal(E'/\Q)\to\Sigma$. We say that a CM abelian variety is \emph{split by $E$} if its Hodge group is.

\begin{lemma}\label{lem:occur}
Let $\pi$ be a profile over $E$ with $\lambda\in\Lambda$. There are $r,j\ge0$ and a CM abelian variety $C$ split by $E$ such that the object with profile $\pi$, twisted by $(-j)$, is a constituent of $H^{N+2j}(A^r\times C)_E$.
\end{lemma}

\begin{proof}
Some constituent $X_0$ of $(V^{\otimes N_0})_E\subset H^{N_0}(A^{N_0})_E$ has highest weight $\lambda$. The difference $\delta_\sigma=c_\sigma(\pi)-c_\sigma(X_0)$ is an integer, because $v_\sigma(\lambda)$ is subtracted on both sides, and $\delta_\sigma+\delta_{\iota\sigma}=N-N_0$. For $j$ large, $0\le\delta_\sigma+j\le N-N_0+2j$. A sum of that many CM lines over $E$ realizes the indices $\delta_\sigma+j$ \cite{Ab05}. Tensor with $X_0$ over $E$.
\end{proof}

\subsection{Universality}

A profile $\pi=(\lambda,N,\alpha)$ over $E$ is \emph{realizable} if there are letters $X_1,\dots,X_N$ over $E$ with weights $\gamma^{(1)},\dots,\gamma^{(N)}$ such that $V_\lambda$ occurs in $\bigotimes_jV_{\gamma^{(j)}}$ and $\sum_jc(X_j)=c(\pi)$.

\begin{lemma}[Universality]\label{lem:univ}
Let $W\subset H^{N+2r}(A^{r'}\times C)$ be an irreducible Hodge substructure, $C$ a CM variety split by $E$, and $X\subset W_E$ a constituent with profile $\pi$ after twisting by $(r)$, assumed effective. Then $W(r)$ embeds in $H^N(B)$ for some abelian variety $B$ if and only if $\pi$ is realizable.
\end{lemma}

\begin{proof}
\emph{Sufficiency.} Realize the letters in $H^1(B_j)$ and put $B=\prod B_j$. The $E$-linear tensor product $\bigotimes_{E,j}X_j$ is a rational direct summand of $\bigotimes_jH^1(B_j)\subset H^N(B)$, cut out by the diagonal idempotent of $E^{\otimes N}$. Any $S$-equivariant embedding of $V_\lambda$ identifies $X$ with a constituent of this summand. Hence $\Hom(W(r),H^N(B))\otimes E\ne0$, and a nonzero rational element is injective.

\emph{Necessity.} Suppose $W(r)\subset H^N(B)$. Let $\fg=\Lie\MT(A\times C\times B)^{\der}=\fs\oplus\ff$. The ideal $\ff$ acts trivially on $W$. Pass to a Galois CM field $E'\supset E$ splitting everything and decompose $H^N(B)_{E'}\subset H^1(B)_{E'}^{\otimes N}$. Some product $Y_1\otimes\dots\otimes Y_N$ of irreducible constituents contains a copy of $X_{E'}$. Write $Y_j=U_j\otimes F_j$ according to $\fs\oplus\ff$, and let the first-index operator on $Y_{j,\sigma}$ be $\mu^{\fs}+\mu^{\ff}+c_{j,\sigma}$. Then $V_\lambda\subset\bigotimes U_j$, and on $\Hom_{\fs}(V_\lambda,\bigotimes U_j)\otimes(\bigotimes F_j)^{\ff}$ the operator $\mu^{\ff}$ vanishes. Therefore $\sum_jc_{j,\sigma}=c_\sigma(\pi)$.

Each $U_j$ has admissible weight. At $\sigma$ where $w_\sigma(U_j)=1$ we have $F_j$ inactive and $c_{j,\sigma}=-v_\sigma(U_j)$. Where $w_\sigma(U_j)=0$ we have $c_{j,\sigma}\in[0,1]$. Let $f_\sigma$ be the sum of the latter shifts and $n_\sigma$ their number, so $0\le f_\sigma\le n_\sigma$ and $f_\sigma+f_{\iota\sigma}=n_\sigma$. Moreover $f_\sigma\in\Z$: assigning arbitrary admissible bits gives an honest object $X'$ containing $V_\lambda$ with shift $c'$, and $c_\sigma(\pi)-c'_\sigma$ is a difference of first indices. Now give bit $1$ to exactly $f_\sigma$ of the inactive $U_j$, compatibly with $\iota$.

This realizes the pullback of $\pi$ over $E'$. The weights involved are defined over $E$ and activity at $\sigma'\in\Gal(E'/\Q)$ depends only on $\sigma'|_E$. Choosing one $\sigma'$ over each representative of $\Sigma/\langle\iota\rangle$ and copying its bits descends the realization to $E$.
\end{proof}

Consequently $A$ is stably dominated if and only if, for every Galois CM field $E'\supseteq E$, every tight profile over $E'$ with weight in $\Lambda$ is realizable. Non-tight profiles reduce to tight ones, since adding a pair of opposite CM lines raises $N$ by two and every slack by one.

\subsection{Fillings and the activity graph}

\begin{definition}
The \emph{activity graph} $\Gam=\Gam(A)$ has vertex set $I$, with $i\sim i'$ if $i\ne i'$ lie in a common $P_\sigma$.
\end{definition}

Admissible weights of $S$ are exactly the choices of an independent set of $\Gam$ and an admissible weight at each of its vertices. Neither $\Gam$ nor the collection of sets $\{P_\sigma\}$ changes when $E$ is enlarged. For $\ell\colon I\to\Z_{\ge0}$ let $\chi(\Gam,\ell)$ be the least number of independent sets, with repetition, covering each $i$ exactly $\ell_i$ times, and $\omega(\Gam,\ell)=\max_Q\sum_{i\in Q}\ell_i$ over cliques $Q$.

\begin{definition}
A \emph{filling} of a dominant weight $\lambda_i$ of $S_i$ is a finite sequence $\vphi=(\gamma_1,\dots,\gamma_\ell)$ of admissible weights of $S_i$ with $V_{\lambda_i}\subset\bigotimes_jV_{\gamma_j}$. Its length is $\ell(\vphi)=\ell$. For $\sigma\in\Sigma_i$ its lower and upper \emph{defects} are
\[
a_\sigma(\vphi)=v_\sigma(\lambda_i)-\sum_jv_\sigma(\gamma_j),\qquad b_\sigma(\vphi)=\sum_ju_\sigma(\gamma_j)-u_\sigma(\lambda_i).
\]
\end{definition}

Defects are nonnegative integers and $a_\sigma+b_\sigma+w_\sigma(\lambda_i)=\ell(\vphi)$. In particular $\ell(\vphi)\ge\max_\sigma w_\sigma(\lambda_i)$.

\begin{lemma}[Assembly]\label{lem:assembly}
A profile $(\lambda,N,\alpha)$ is realizable if and only if there are fillings $\vphi_i$ of the $\lambda_i$ such that $\chi(\Gam,(\ell(\vphi_i))_i)\le N$ and, for every $\sigma$,
\[
\sum_{i\in P_\sigma}a_\sigma(\vphi_i)\le\alpha_\sigma,\qquad\sum_{i\in P_\sigma}b_\sigma(\vphi_i)\le\beta_\sigma .
\]
\end{lemma}

\begin{proof}
A constituent $V_\lambda$ of $\bigotimes_jV_{\gamma^{(j)}}$ is the same as a choice of constituent $V_{\lambda_i}$ in the tensor product of the $i$-components for each $i$, and the supports of the letters form a covering as above. Fix such data. At $\sigma$, exactly one component of each active letter contributes, and the shift of the active letters totals $\sum_{i\in P_\sigma}(-\sum_jv_\sigma(\gamma_j))$. The $n_\sigma=N-\sum_{i\in P_\sigma}\ell(\vphi_i)$ remaining letters contribute any integer in $[0,n_\sigma]$. The profile obtained from the active letters alone has lower slack $\sum a_\sigma$ and upper slack $\sum b_\sigma$ in degree $N-n_\sigma$, and $n_\sigma=(\alpha_\sigma-\sum a_\sigma)+(\beta_\sigma-\sum b_\sigma)$. So suitable bits exist exactly under the two inequalities.
\end{proof}

\section{Exact factors}\label{sec:local}

Let $\Lambda_i$ be the sublattice of $X^*(S_i)$ generated by the admissible weights. It contains the image of $\Lambda$. In this section $\lambda$ denotes a dominant weight of the single factor $S_i$.

\begin{definition}
A filling $\vphi$ of $\lambda$ is \emph{exact} if $\ell(\vphi)=w_\sigma(\lambda)$ for every $\sigma\in\Sigma_i$; equivalently all its defects vanish. The factor $S_i$ is \emph{exact} if every dominant $\lambda\in\Lambda_i$ admits an exact filling.
\end{definition}

Concatenating exact fillings of $\lambda$ and $\lambda'$ gives an exact filling of $\lambda+\lambda'$. It is therefore enough to treat generators of the monoid of dominant weights in $\Lambda_i$.

\subsection{Fillings in restricted type A}

Identify $\Lambda_i$ with $\Z^d/\Z(1,\dots,1)$ and represent $\lambda$ by $\lambda_1\ge\dots\ge\lambda_d$. For an integral lift $\nu\in\Z^d$ of $\lambda$ put $P(\nu)=\sum_{\nu_j>0}\nu_j$ and $M(\nu)=-\sum_{\nu_j<0}\nu_j$. The $\GL_d$-module of highest weight $\nu$ occurs in $U^{\otimes P}\otimes(U^\vee)^{\otimes M}$ if and only if $P-P(\nu)=M-M(\nu)\ge0$. At a place of signature $(p,q)$, writing $\nu^{\mathrm{hi}}=\sum_{j\le p}\nu_j$ and $\nu^{\mathrm{lo}}=\sum_{j>d-p}\nu_j$, the defects of such a filling are
\begin{equation}\label{eq:defA}
a=M+\nu^{\mathrm{lo}},\qquad b=P-\nu^{\mathrm{hi}},\qquad w= \nu^{\mathrm{hi}}-\nu^{\mathrm{lo}} .
\end{equation}
Extra pairs $(U,U^\vee)$ only increase defects, so we always take $P=P(\nu)$, $M=M(\nu)$ and identify fillings with lifts $\nu$. For one column the outcome is as follows.
\[
\begin{array}{lll}
\toprule
\text{lift of }\omega_k & a & b\\\midrule
(1^k,0^{d-k}),\ \ell=k & \max(k-q,0) & \max(k-p,0)\\
(0^k,(-1)^{d-k}),\ \ell=d-k & \max(q-k,0) & \max(p-k,0)\\\bottomrule
\end{array}
\]

\subsection{The classification}

\begin{theorem}\label{thm:local}
The factor $S_i$ is exact if and only if it belongs to one of the classes $C_n$, extreme $A_{d-1}$, $B_n$, $\Drr_n$, or restricted $A_{d-1}$ with $|p_\sigma-q_\sigma|\le1$ for all $\sigma\in\Sigma_i$. If it is not exact, there are a dominant weight $\lambda$ in the root lattice and a tight profile supported on $\lambda$, over $E$ or over a quadratic extension of $E$, which is not realizable.
\end{theorem}

\begin{proof}[Proof: the exact classes]
\emph{$C_n$.} In coordinates $\lambda_1\ge\dots\ge\lambda_n\ge0$ we have $w=|\lambda|=\sum\lambda_j$. The weight $\omega_k$ occurs in $\bigw^kU\subset U^{\otimes k}$.

\emph{Extreme $A$.} Every fundamental weight is admissible and has width one.

\emph{Restricted $A$ with $|p-q|\le1$.} Use the standard lift for columns of height $k\le d/2$ and the dual lift otherwise. In both cases the length $\min(k,d-k)$ is at most $\min(p,q)$, so both defects vanish. This is the construction of \cite[Thm.~10]{Ab12}.

\emph{$B_n$.} Here $\mu=(1,0,\dots,0)$ and $w=2\lambda_1$. For $k<n$, $\omega_k=\omega_n+x\omega_n$, where $x$ reverses the last $n-k$ coordinates. For minuscule $\mu,\nu$ the module $V_{\mu+x\nu}$ occurs in $V_\mu\otimes V_\nu$ whenever $\mu+x\nu$ is dominant and $x$ is in the Weyl group, so $V_{\omega_k}\subset V_{\omega_n}^{\otimes2}$. The generator $\omega_n$ itself costs one.

\emph{$\Drr_n$.} Again $w=2\lambda_1$. For $k\le n-2$ the same recipe writes $\omega_k$ as $\omega_n$ plus a weight of one of the half-spin modules, so $V_{\omega_k}$ occurs in the corresponding tensor product. The half-spin generators cost one each.
\end{proof}

\begin{proof}[Proof: the inexact classes]
\emph{Restricted $A$.} Let $r=\min_{\sigma\in\Sigma_i}\min(p_\sigma,q_\sigma)$, attained at $\sigma_0$. Replacing $U$ by $U^\vee$ we assume $p_{\sigma_0}=r$. By hypothesis $2r\le d-2$. Put $k=r+1\le d/2$ and $\lambda=d\,\omega_k$, which lies in the root lattice. A filling mixing $s$ standard and $d-s$ dual columns has length $sk+(d-s)(d-k)$, and at $\sigma_0$ has defects $((d-s)(d-2k+1),\,s)$ and width $dr$. Let $N=\max_\sigma w_\sigma(\lambda)$.

If $N<dk$, no filling fits in degree $N$. Otherwise $N=dk$. If $k<d/2$ only $s=d$ is possible, with defects $(0,d)$ at $\sigma_0$; prescribe $\alpha_{\sigma_0}=d$. If $k=d/2$, pass to a compositum $E'=EF_1$ with a real quadratic field $F_1\not\subset E$. Above $\sigma_0$ there are two embeddings in distinct places. Prescribe lower slack $0$ at one and $d$ at the other. The first forces $s=d$ and the second $s=0$. All remaining slacks may be chosen arbitrarily.

\emph{$\Dhh_n$.} Here $\Lambda_i=\Z^n$ and every filling of $\lambda$ has length at least $|\lambda|=\sum_j|\lambda_j|$. Write $\mu_\sigma=\tfrac12(1,\dots,1,\eps_\sigma)$. Take $\lambda=(2,\dots,2,-2)=4\omega_{n-1}$, in the root lattice, so that every filling has length at least $2n$. If $n$ is odd, $w_\sigma(\lambda)=2n-2$ everywhere. If $n$ is even, $w_\sigma(\lambda)=2n-2-2\eps_\sigma$. If every $\eps_\sigma=-1$, replace $\lambda$ by $4\omega_n$. Then either $N=2n-4<2n$, or both signs occur and $N=2n$. In the latter case a filling of length $2n$ has defects $(2,2)$ wherever $\eps_\sigma=1$, and we prescribe $\alpha_\sigma=4$ there.
\end{proof}

\begin{remark}
For even $n$ and constant sign the unscaled weight $2\omega_{n-1}$ is Abdulali's example \cite[\S5]{Ab02}. With CM coefficients the odd ranks and the mixed-sign cases fail as well. For a single place of restricted type $A$ with $q-p>2$, the obstruction carried by $\omega_{p+1}$ appears in \cite[\S7]{Jiang2}.
\end{remark}

The next lemma isolates what the doubling argument shows in general.

\begin{lemma}\label{lem:double}
Suppose that for some dominant $\lambda\in\Lambda$ supported on $S_i$ no exact filling exists. Then over any $E'\supseteq E$ of even relative degree there is an unrealizable tight profile with weight $\lambda$.
\end{lemma}

\begin{proof}
Let $N=\max_\sigma w_\sigma(\lambda)$. The fibre over each $\sigma$ has even cardinality at least two. Give half of each fibre, chosen compatibly on representatives of places, lower slack $0$ and the other half lower slack $N-w_\sigma(\lambda)$. A realization would need a filling with $a_\sigma=b_\sigma=0$ at every active $\sigma$.
\end{proof}

\section{The classification}\label{sec:global}

Recall that a finite graph is \emph{perfect} if each induced subgraph has equal chromatic and clique numbers. By Lov\'asz's replication lemma \cite{Lovasz}, a perfect graph satisfies $\chi(\Gam,\ell)=\omega(\Gam,\ell)$ for every $\ell\colon I\to\Z_{\ge0}$.

\begin{theorem}\label{thm:main}
A complex abelian variety $A$ is stably dominated if and only if
\begin{enumerate}[label=(\roman*)]
\item every simple factor of $S$ is exact, in the sense of Theorem~\ref{thm:local};
\item the activity graph $\Gam(A)$ is perfect;
\item every clique of $\Gam(A)$ is contained in $P_\sigma$ for some $\sigma$.
\end{enumerate}
Conditions (ii) and (iii) together say that $\chi(\Gam,\ell)=\max_\sigma\sum_{i\in P_\sigma}\ell_i$ for all $\ell\colon I\to\Z_{\ge0}$.
\end{theorem}

\begin{proof}
For the reformulation: each $P_\sigma$ is a clique, so $\max_\sigma\ell(P_\sigma)\le\omega(\Gam,\ell)\le\chi(\Gam,\ell)$. Under (ii) and (iii) both are equalities. Conversely, indicator functions of cliques give (iii) and indicator functions of vertex sets give (ii).

\emph{Sufficiency.} Let $\pi=(\lambda,N,\alpha)$ be a profile over any $E'\supseteq E$ with $\lambda\in\Lambda$. Choose exact fillings $\vphi_i$ and put $\ell_i=\ell(\vphi_i)$. For each $\sigma$, $\ell(P_\sigma)=w_\sigma(\lambda)\le N$. Hence $\chi(\Gam,\ell)\le N$. All defects vanish, so Lemma~\ref{lem:assembly} applies.

\emph{Necessity.} If (i) fails, Theorem~\ref{thm:local} provides an unrealizable profile over $E$ or a quadratic extension. Now suppose (i) holds and (ii) or (iii) fails. Let $\theta_i$ be the highest root of $S_i$, so that $w_\sigma(\theta_i)=2$ at active places. For $Q\subseteq I$ put $\lambda=\sum_{i\in Q}\theta_i\in\Lambda$, take $N=\max_\sigma w_\sigma(\lambda)=2\max_\sigma|Q\cap P_\sigma|$ and choose any admissible slacks. Every filling of $\theta_i$ has length at least two. By Lemma~\ref{lem:assembly} a realization would give $N$ independent sets covering each vertex of $Q$ at least twice.

We test such indicator weights because in general $\chi(\Gam,\ell)>M$ need not imply $\chi(\Gam,2\ell)>2M$; Gr\"otzsch's graph, with chromatic number four and twofold chromatic number five, is an example. If $Q$ is a clique contained in no $P_\sigma$, then $N<2|Q|$ and no such covering exists. If (iii) holds and (ii) fails, Lov\'asz's characterization of perfect graphs \cite{Lovasz2} provides $Q$ with $|Q|>\alpha(\Gam[Q])\,\omega(\Gam[Q])$, where $\alpha$ is the independence number. Each independent set contains at most $\alpha(\Gam[Q])$ vertices of $Q$, so a covering would give $2|Q|\le N\,\alpha(\Gam[Q])\le2\,\omega(\Gam[Q])\,\alpha(\Gam[Q])$.

In both cases Lemma~\ref{lem:occur} produces the corresponding substructure of some $H^*(A^r\times C)$ and Lemma~\ref{lem:univ} shows that its maximal twist occurs on no abelian variety.
\end{proof}

\begin{corollary}\label{cor:ghc}
If $A$ satisfies (i)--(iii) and $\HC$ holds, or merely the hypotheses of Theorem~\ref{thm:proj} hold, then the generalized Hodge conjecture holds on $A^r\times C$ for all $r$ and all CM abelian varieties $C$.
\end{corollary}

\begin{remark}
The dominating varieties produced by the proof are products of lifts attached to $(S,\mu^{\der})$. Condition (iii) needs checking only on maximal cliques. The whole criterion is decidable from finite data: the signatures at the finitely many places of a splitting field.
\end{remark}

\subsection{Consequences for familiar classes}

\begin{corollary}\label{cor:classes}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If no factor has an inactive place, $\Gam$ is complete and $P_\sigma=I$, so $A$ is stably dominated exactly when every factor is exact. For products of PEL type without compact factors this recovers and combines the criteria of \cite{Ab97,Ab12,Ab15}.
\item If $|P_\sigma|\le1$ for all $\sigma$, as for Mumford's fourfolds and their higher analogues \cite{Mumford,Zheng}, then $\Gam$ has no edges and only (i) matters.
\item More generally (ii) and (iii) hold whenever the maximal sets among the $P_\sigma$ are pairwise disjoint, or form a chain, or whenever $\Gam$ is chordal and each of its maximal cliques lies in some $P_\sigma$.
\item Suppose $A=A_1\times A_2$, that $\MT(A)^{\der}$ is isogenous to $\MT(A_1)^{\der}\times\MT(A_2)^{\der}$, and that every union of an active set for $A_1$ with an active set for $A_2$ is an active set for $A$. This holds, for instance, if the Galois actions on the two collections of factors and their active sets factor through linearly disjoint fields. If both $A_j$ satisfy (ii) and (iii), so does $A$.
\end{enumerate}
\end{corollary}

\begin{proof}
In (a), (b) and (c), every nonempty set of factors contains one whose closed neighbourhood inside that set lies in a single $P_\sigma$; for chordal graphs take a simplicial vertex. Packing greedily in the reverse of this elimination order proves the weighted form of (ii) and (iii). In (d), $\Gam(A)$ is the join of $\Gam(A_1)$ and $\Gam(A_2)$. The join of perfect graphs is perfect and each of its cliques is a union of two cliques.
\end{proof}

The independence in (d) cannot simply be dropped; see Example~\ref{ex:pair}.

\subsection{Examples}

In Examples~\ref{ex:six}--\ref{ex:pair}, $F$ is a cyclic totally real field with group $\langle g\rangle$, $K=F(\sqrt{-1})$, and each abelian variety is a very general member of the PEL family of a $K$-Hermitian plane $\langle1,t\rangle$, indefinite exactly where $t<0$. Its derived group is the image of $\Res_{F/\Q}\SU_2$, because conjugates of the cocharacter generate the noncompact real factors and $\Res_{F/\Q}\SU_2$ is $\Q$-simple. Write $V_\C=\bigoplus_{i\in I}(U_i\oplus U_i^\vee)$. Inside the Galois-stable summand $\bigotimes_{i\in I}(U_i\otimes U_i^\vee)$ of $H^{2|I|}(A)_\C$, the constituent $\bigotimes_i\fs_i$ has multiplicity one and Galois-stable highest weight. It descends to an absolutely irreducible rational Hodge structure $W_A\subset H^{2|I|}(A)$ on which the centre of $\MT(A)$ acts trivially.

\begin{example}[A sixfold]\label{ex:six}
Let $F=\Q(\zeta_7)^+$ and let $t$ be negative at exactly two places, so $\dim A=6$ with signatures $(1,1),(1,1),(2,0)$ above one embedding of $\Q(\sqrt{-1})$. The sets $P_\sigma$ are the edges of a triangle and (iii) fails. The $27$-dimensional structure $W_A\subset H^6(A)$ has Hodge numbers
\[
(h^{0,6},\dots,h^{6,0})=(0,3,6,9,6,3,0).
\]
Thus $W_A(1)$ is effective of weight four. Any realization needs two letters on each factor, packed into six slots, so $W_A(1)$ occurs in $H^4$ of no abelian variety. The generalized Hodge conjecture asks for a divisor on $A$ supporting $W_A$. For comparison, the smallest abelian variety in \cite{Ab02} carrying such an obstruction has dimension twelve.
\end{example}

\begin{example}[A pentagon]\label{ex:five}
Let $F=\Q(\zeta_{11})^+$ and let $t$ be negative exactly at two places $v,gv$. Then $\dim A=10$ and the $P_\sigma$ are the edges of the $5$-cycle: (iii) holds and (ii) fails. Again $W_A\subset H^{10}(A)$ has level four. Ten letters, two per vertex, need five slots, and since cohomological degree and level have the same parity the least possible degree is six. It is attained by adding one CM line.
\end{example}

\begin{example}[Two good factors, one bad product]\label{ex:pair}
Let $[F:\Q]=4$ with places $v_j=g^jv_0$. Let $A_1$ be indefinite at $v_0,v_1$ and $A_2$ at $v_0,v_2$, with independent very general periods. The graph of $A_1$ is a $4$-cycle and that of $A_2$ two disjoint edges; both satisfy Theorem~\ref{thm:main}. In $A_1\times A_2$ the factors $x_0,x_1$ of $A_1$ and $y_1$ of $A_2$ are pairwise simultaneously active, at three different places. Hence $A_1\times A_2$ is not stably dominated.
\end{example}

\subsection{Dimension at most five}

\begin{corollary}\label{cor:five}
Every abelian variety of dimension at most five is stably dominated. Consequently $\HC$ implies the generalized Hodge conjecture on all products $A^r\times C$ with $\dim A\le5$ and $C$ of CM type. By Example~\ref{ex:six} the bound five is sharp.
\end{corollary}

\begin{proof}
Let $\dim V\le10$. Group the irreducible constituents of $V_\C$ into \emph{blocks}: a single constituent if it is isomorphic to its own polarized dual through an alternating form, and otherwise a constituent together with a distinct partner (its dual, or a second copy when the form is symmetric).

\emph{Local conditions.} A constituent involving a factor of class $\Dhh_n$ contains an orthogonal $2n$-dimensional tensor factor. Its block has dimension at least $4n\ge16$, whether doubled or completed to an alternating self-dual product. A restricted factor $A_{d-1}$ contributes a non-self-dual $d$-dimensional factor, costing $2d$ per block. Failure of exactness with $d\ge6$ costs at least $12$. With $d\in\{4,5\}$ it requires active places of two different signatures, hence a second factor in the same Galois orbit and cost at least $\min(4d,2d^2)=16$.

\emph{Global conditions.} Suppose (ii) or (iii) fails. Choose $Q\subset I$ minimal such that either $Q$ is a clique in no $P_\sigma$ or the induced subgraph $\Gam[Q]$ has $\chi>\omega$. In the first case $|Q|\ge3$. In the second $|Q|\ge5$, all graphs on at most four vertices being perfect. No $i\in Q$ is active at every $\sigma$, since deleting such a vertex would preserve the failure.

Assign each $i\in Q$ to one block whose support $J$ contains $i$; let $t_J\le|J|$ be the number assigned to that block. A doubled block has dimension at least $2^{|J|+1}\ge4t_J$. A single alternating block is isomorphic to its polarized dual, so its shift is $\tfrac12$ everywhere and exactly one factor of its support $J$ is active at each $\sigma$. Thus $|J|\ge2$, and every tensor factor is self-dual. Self-dual minuscule representations have even dimension, and the orthogonal ones have dimension at least $6$. If $|J|=2$ one factor is orthogonal and the dimension is at least $12$. If $|J|\ge3$ and some factor exceeds dimension $2$, the dimension is at least $16$. If all factors are planes, $|J|$ is odd, and $2^{|J|}\ge4|J|$ for $|J|\ge5$.

The only block of dimension less than $4t_J$ is therefore the eight-dimensional product of three planes. If it occurs, at most two dimensions remain, which can hold only one further factor active everywhere. Then $\Gam$ is edgeless or a star and (ii), (iii) hold. Otherwise $\dim V\ge4|Q|\ge12$.
\end{proof}

\section{Restricted coefficients}\label{sec:variants}

\subsection{A fixed splitting field}

Fix $E$ and ask only that $A^r\times C$ be dominated for CM varieties $C$ split by $E$. One further local behaviour survives.

\begin{definition}
A restricted factor $A_{d-1}$ is of \emph{boundary type over $E$} if $d=2m$, exactly one place $\{\sigma_0,\iota\sigma_0\}$ of $E$ has $\min(p,q)=m-1$, and all other active places, of which there is at least one, have $p=q=m$. We call $\sigma_0$ and $\iota\sigma_0$ its \emph{exceptional} embeddings.
\end{definition}

\begin{lemma}\label{lem:boundary}
Let $S_i$ be of boundary type, $\lambda_1\ge\dots\ge\lambda_{2m}$, $g=\lambda_m-\lambda_{m+1}$ and $\ell_0=\sum_ka_k\min(k,2m-k)$, where $a_k=\lambda_k-\lambda_{k+1}$. Then $w=\ell_0$ at balanced places and $w=\ell_0-g$ at the exceptional place. For each $0\le j\le g$ there is a filling of length $\ell_0$ with zero defects at balanced places and defects $(j,g-j)$ at $\sigma_0$.
\end{lemma}

\begin{proof}
Columns of height other than $m$ have length at most $m-1$ and are exact everywhere. A middle column has width $m-1$ at $\sigma_0$ and contributes one unit of defect on a side determined by the choice between $U$ and $U^\vee$.
\end{proof}

\begin{theorem}\label{thm:fixed}
Every $A^r\times C$ with $C$ a CM abelian variety split by $E$ is dominated by abelian varieties if and only if
\begin{enumerate}[label=(\roman*)]
\item every factor is exact or of boundary type over $E$;
\item $\Gam(A)$ is perfect;
\item every clique $Q$ is contained in some $P_\sigma$ such that $\sigma$ is exceptional for no member of $Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Sufficiency.} For each factor let $\ell_i=\max_\sigma w_\sigma(\lambda_i)$; this is the length of an exact filling or the number $\ell_0$ above. Given a clique $Q$ and $\sigma$ as in (iii), $\ell(Q)\le w_\sigma(\lambda)\le N$, so the fillings pack into $N$ slots. At any $\sigma$ the total defect is $\sum g_i$ over the boundary factors in $P_\sigma$ exceptional there, and equals $\ell(P_\sigma)-w_\sigma(\lambda)\le\alpha_\sigma+\beta_\sigma$. Distribute it greedily so that at most $\alpha_\sigma$ falls on the lower side, using Lemma~\ref{lem:boundary}, and apply Lemma~\ref{lem:assembly}.

\emph{Necessity of (i).} For $\Dhh_n$ and for restricted $A$ with $r+1<d/2$ or $N<dk$, the witnesses in the proof of Theorem~\ref{thm:local} live over $E$. The remaining restricted case has $d=2m$, $r=m-1$, some balanced place and at least two unbalanced places, represented by $\sigma_1,\sigma_2$. With $\lambda=d\,\omega_m$ and $N=dm$, a filling with $s$ standard columns has at $\sigma_j$ lower defect $e_j(s)\in\{s,d-s\}$. Choose $\alpha_{\sigma_1}$ so as to force one extreme value $s\in\{0,d\}$, and $\alpha_{\sigma_2}$ so as to exclude that value.

\emph{Necessity of (ii), (iii).} Put $\eta_i=\theta_i$ for exact factors and $\eta_i=2\omega_m$ for boundary factors; both lie in the root lattice. Every filling of $\ell_i\eta_i$ has length at least $\ell_ic_i$, where $c_i=\max_\sigma w_\sigma(\eta_i)$, and $w_\sigma(\eta_i)<c_i$ exactly when $\sigma\notin\Sigma_i$ or $\sigma$ is exceptional for $i$. If $Q$ violates (iii), the profile on $\sum_{i\in Q}\eta_i$ of degree $\max_\sigma w_\sigma<\sum_{i\in Q}c_i$ is unrealizable. If (ii) fails, replace each $\eta_i$ by $(c/c_i)\eta_i$ with $c$ a common multiple, and choose $Q$ with $|Q|>\alpha(\Gam[Q])\,\omega(\Gam[Q])$ as in the proof of Theorem~\ref{thm:main}. Then the maximal width is at most $c\,\omega(\Gam[Q])$, and a realization would give $c\,|Q|\le c\,\omega(\Gam[Q])\,\alpha(\Gam[Q])$.
\end{proof}

For instance, let $A$ be a general PEL twelvefold with multiplication by a Galois quartic CM field $K$ and signatures $(2,4)$ and $(3,3)$. Then $A^r\times C$ is dominated whenever the Hodge group of $C$ is split by $K$, although $A$ is not stably dominated.

\subsection{No CM coefficients}

Domination of the powers of $A$ alone depends on the centre of $\MT(A)$, and we have no complete answer. Three cases are accessible. Here the profiles to be tested are those of actual constituents of the $H^N(A^r)$, twisted maximally; Lemmas~\ref{lem:univ} and~\ref{lem:assembly} still apply to them.

\begin{proposition}\label{prop:nocm}
Suppose every factor of $S$ is exact. Then all powers of $A$ are dominated by abelian varieties if and only if (ii) and (iii) of Theorem~\ref{thm:main} hold.
\end{proposition}

\begin{proof}
Sufficiency is contained in Theorem~\ref{thm:main}. For necessity, $\fs_i\subset\End V$ and the Cartan component of $\bigotimes_i\fs_i^{\otimes\ell_i}$ is a constituent of $H^{2\sum\ell_i}(A^{r})$ for suitable $r$, with trivial central character. Its intrinsic spectrum at $\sigma$ is $[-\ell(P_\sigma),\ell(P_\sigma)]$, so its maximal twist has degree $2\max_\sigma\ell(P_\sigma)$. Conclude as before.
\end{proof}

\begin{proposition}\label{prop:gl}
Let $A$ be an abelian $d$-fold with multiplication by an imaginary quadratic field, of signature $(p,q)$ with $1\le p\le q$, such that $\MT(A)^{\der}_\C\simeq\SL_d$ acts on $V_\C$ through the standard representation and its dual. All powers of $A$ are dominated by abelian varieties if and only if $p=1$ or $q-p\le1$.
\end{proposition}

\begin{proof}
One direction is Theorem~\ref{thm:main}. Assume $2\le p\le q-2$ and let $U\subset V_\C$ be the eigenspace with $p$ holomorphic forms. The Cartan component $X$ of $\bigw^{p+1}U\otimes\bigw^{q-1}U^\vee\subset H^d(A)_\C$ has $\GL_d$ weight $\nu=(1^{p+1},(-1)^{q-1})$. By \eqref{eq:defA} its first indices run from $q-p-1$ to $d-1$. The only other constituent in its rational span is the dual, so an irreducible $W\subset H^d(A)$ containing $X$ has level $d-2$, and the profile of $X(1)$ has slacks $(q-p-2,\,0)$. The three candidate fillings of $2\omega_{p+1}$ have $(a,b,\ell)$ equal to $(0,2,2p+2)$, $(q-p-1,1,d)$ and $(2q-2p-2,0,2q-2)$. Each violates $b\le0$ or $a\le q-p-2$.
\end{proof}

For $(p,q)=(2,4)$ this is a second sixfold not dominated by abelian varieties; here $X$ is the irreducible summand of highest weight $2\omega_3$ in $\bigw^3U\otimes\bigw^3U^\vee\subset H^6(A)_\C$, of level four. Abdulali's earlier positive statement for imaginary quadratic multiplication was later restricted to $|p-q|=1$ \cite[App.~B.5]{Ab16}. With an auxiliary CM elliptic curve and $q-p>2$, compare \cite{Jiang2}.

\subsection{Products of type III}

Let the Hodge group $\Hg(A)$ be semisimple and suppose every factor $S_i$ has class $\Dhh_{n_i}$ and is active at every $\sigma$ with cocharacter $\tfrac12(1,\dots,1,\eps_{i\sigma})$. This is the situation of a product of general type III PEL varieties.

\begin{proposition}\label{prop:dh}
In this situation all powers of $A$ are dominated by abelian varieties if and only if the set
\[
\{\eps_\sigma:\sigma\in\Sigma\}\ \cup\ \{\eps_\sigma\circ\tau:\sigma\in\Sigma\}
\]
exhausts $\{\pm1\}^I$, where $\eps_\sigma=(\eps_{i\sigma})_i$ and $\tau$ reverses the coordinates with $n_i$ odd. The same criterion holds after adjoining exact factors of class $C_n$, $B_n$, $\Drr_n$ or balanced $A$ that are active everywhere.
\end{proposition}

\begin{proof}
For $\lambda_i\in\Z^{n_i}$ put $R_i=\sum_{j<n_i}\lambda_{ij}$. Twice the top eigenvalue is $R_i+\eps_{i\sigma}\lambda_{in_i}$. Twice the absolute value of the bottom eigenvalue is the same number if $n_i$ is even and $R_i-\eps_{i\sigma}\lambda_{in_i}$ if $n_i$ is odd. Since $\Gam$ is complete, no realization has fewer than $\sum_i|\lambda_i|$ letters, and a twist of the constituent does occur in that degree on a power of $A$, by tensoring exterior powers of the constituents of $V$. The level equals $\sum_i|\lambda_i|$ if and only if for some $\sigma$ either $\eps_{i\sigma}\lambda_{in_i}\ge0$ for all $i$ or $(\eps_\sigma\circ\tau)_i\lambda_{in_i}\ge0$ for all $i$. It suffices to test $\lambda_i\in\{2\omega_{n_i-1},2\omega_{n_i}\}$ for all $i$, and all such combinations occur in the cohomology of powers of $A$. This is the stated criterion. Adjoined factors of the listed classes contribute equally to the level and to the length.
\end{proof}

When $|I|=1$ one recovers the dichotomy of \cite{Ab02}: odd rank is always dominated and even rank precisely when the discriminant is not a square. A simple type III variety whose centre has degree $e$ contributes $e$ elements of $I$, and the $2^e$ required patterns are then rarely all present; likewise two independent factors of odd rank over $\Q$ supply only one pattern and its negative. Both phenomena are reflected in the corrections \cite[App.~B.1, B.4]{Ab16}. Success with $|I|>1$ is possible: for two factors of odd rank it happens as soon as some $\eps_\sigma$ differs from another in exactly one coordinate.

\section{What is left when domination fails}\label{sec:seeds}

Failure of stable domination says that the generalized Hodge conjecture for $A^r\times C$ needs sources outside abelian varieties. This section measures how many.

\subsection{Level one}

\begin{proposition}\label{prop:one}
Assume $\HC$. For every abelian variety $X$ and every Hodge substructure $W\subset H^N(X)$ of level at most one, $W$ is supported in codimension $\lfloor N/2\rfloor$.
\end{proposition}

\begin{proof}
The maximal twist of an irreducible summand is $\Q$ or an effective polarizable structure of weight one, hence $H^1$ of an abelian variety.
\end{proof}

This observation is standard. Consistently with it, every profile of degree one is a letter, so all obstructions arising from Theorem~\ref{thm:main} have level at least two.

\subsection{Finitely many seeds over a fixed field}

Call a profile $\pi$ over $E$ \emph{geometric} if some smooth projective variety $Y$ has in $H^N(Y)_E$ a constituent isomorphic to the object with profile $\pi$, isomorphism being tested in the Tannakian category generated by $H^1(A)$, $H^1$ of CM varieties and $H^N(Y)$. Sums of geometric profiles are geometric, by taking products.

\begin{theorem}\label{thm:seeds}
Fix $A$ and $E$. There is a finite set $\Xi$ of unrealizable tight profiles over $E$ with weights in $\Lambda$ such that every tight profile over $E$ with weight in $\Lambda$ is a sum of elements of $\Xi$ and realizable profiles. If every element of $\Xi$ is geometric, realized on varieties $Y_1,\dots,Y_s$, and the Hodge conjecture holds on products of the $Y_j$ with abelian varieties, then the generalized Hodge conjecture holds on $A^r\times C$ for all $r$ and all CM varieties $C$ split by $E$.
\end{theorem}

\begin{proof}
For $\sigma\in\Sigma$ let $\cM_\sigma$ be the monoid of profiles over $E$ with $\lambda\in\Lambda$ and $\alpha_\sigma=0$. Recording $\alpha_\tau$ for one $\tau$ in each place identifies $\cM_\sigma$ with the set of points of the lattice $\Lambda\oplus\Z\oplus\Z^{|\Sigma|/2}$ in a convex cone cut out by finitely many rational linear conditions: dominance of $\lambda$, $0\le\alpha_\tau\le N-w_\tau(\lambda)$, and $\alpha_\sigma=0$ or $\alpha_{\iota\sigma}=N-w_{\iota\sigma}(\lambda)$. Linearity of $w_\tau$ on the dominant chamber is used here. The cone contains no line. By Gordan's lemma $\cM_\sigma$ is a finitely generated monoid. Every tight profile lies in some $\cM_\sigma$. Let $\Xi$ consist of the unrealizable members of chosen finite generating sets.

Given irreducible $W\subset H^{N'}(A^r\times C)$ of level $N$, decompose the profile of a constituent of $W((N'-N)/2)$. The corresponding product $Y$ of seeds and abelian varieties admits a nonzero morphism $H^N(Y)\to W((N'-N)/2)$. Realized by a correspondence, it exhibits the required support.
\end{proof}

Two limitations are inherent in the statement. The set $\Xi$ depends on $E$: for a factor of boundary type over $E$ one has $\Xi=\varnothing$, while over a quadratic extension seeds are required. And geometricity of the seeds is an existence statement about unknown varieties.

\subsection{Explicit seeds at one place}

Suppose $S$ is absolutely simple, so there is one relevant place. For dominant $\lambda\ne0$ write $o(\lambda)=(\lambda,w(\lambda),0)$.

\begin{proposition}\label{prop:seeds1}
Every profile is a sum of profiles $o(\mu)$, with $\mu$ running over an additive generating set of the dominant weights in $\Lambda$, and CM lines. Consequently the non-realizable $o(\mu)$ form a sufficient set of seeds. Explicitly:
\begin{enumerate}[label=(\alph*)]
\item restricted $A_{d-1}$, $p<q$, $\Lambda=\Z^d/\Z$: the seeds are $o(\omega_k)$ for $p<k<q$, of degree $p$;
\item $\Dhh_n$ with $\eps=1$ and $\Lambda=\Z^n$: for $n$ even the single seed $o(2\omega_{n-1})$ of degree $n-2$; for $n$ odd the two seeds $o(2\omega_{n-1})$ and $o(2\omega_n)$ of degree $n-1$.
\end{enumerate}
In each case no seed can be omitted if only sums of profiles are used.
\end{proposition}

\begin{proof}
If $\lambda=\sum\mu_j$ then $(\lambda,N,\alpha)=\sum_jo(\mu_j)$ plus $\alpha$ lines raising the lower slack and $\beta$ lines raising the upper slack. In (a) the table of \S\ref{sec:local} shows $o(\omega_k)$ realizable exactly for $k\le p$ or $k\ge q$. In (b) the dominant monoid of $\Z^n$ is generated by $\omega_1,\dots,\omega_{n-2}$, $\omega_{n-1}+\omega_n$, $2\omega_{n-1}$, $2\omega_n$, each realized by an exterior power of length $|\mu|$; the widths are read off from \S\ref{sec:variants}. Each listed $\mu$ is indecomposable in the dominant monoid and $o(\mu)$ has no slack, so $o(\mu)$ is an atom of the monoid of profiles.
\end{proof}

For $q-p>2$ and $A$ arising from suitable cyclic covers, Jiang \cite{Jiang2} constructs a smooth projective $p$-fold realizing $o(\omega_{p+1})$.

\subsection{Joint seeds}

\begin{proposition}\label{prop:joint}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item In Example~\ref{ex:six}, where $\Lambda=\Z^3$, let $\pi=((1,1,1),2,0)$. The object with profile $\pi$ is not a constituent of any tensor product $X_1\otimes_E\dots\otimes_EX_s$ of effective objects of total weight $2$ each supported on at most one factor.
\item Let $S$ have two restricted factors $A_5$, active at the same three places with $p=(2,2,3)$ and $p=(2,3,2)$. The profile with weight $(\omega_3,\omega_3)$ and degree $5$ is not a sum of two nonzero profiles.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Each of the three factors must act nontrivially on some $X_j$, and an effective object with nonzero highest weight has positive weight. (b) The widths are $(2,2,3)$ and $(2,3,2)$. Since $\omega_3$ is indecomposable, a splitting would either separate the factors, requiring degree at least $3+3$, or split off a profile of weight zero, impossible because the slacks vanish at the second place.
\end{proof}

Thus, beyond the one-place situation, seeds attached to individual factors do not suffice even when every factor is active at every place. Part (b) presupposes $(\omega_3,\omega_3)\in\Lambda$; the same happens for $(6\omega_3,6\omega_3)$ in degree $30$ as far as separation of the two factors is concerned.

\section{Dependencies and open questions}\label{sec:outlook}

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}\toprule
Result & Inputs beyond standard facts\\\midrule
Thm.~\ref{thm:proj} & Lifts, comparisons, volumes, endgame and specialization from \Hseven{2--6, 8, 12}; enlargement and recovery from \Hseven{8--9, 11, 13, 17}; compressions adapted from \cite{gen08,split08}. Conditional on $\mathsf W$.\\
Prop.~\ref{prop:nospec} & Lifts of \Hseven{3}.\\
Thms.~\ref{thm:local}, \ref{thm:main}, \ref{thm:fixed} & Lifts of \Hseven{3}; classification of admissible weights \cite{Deligne,Milne}; \cite{Lovasz,Lovasz2}.\\
Cors.~\ref{cor:ghc}, \ref{cor:five} & The implication for supports assumes $\HC$.\\
Props.~\ref{prop:nocm}--\ref{prop:dh}, Thm.~\ref{thm:seeds} & As for Thm.~\ref{thm:main}.\\\bottomrule
\end{tabular}
\end{center}

The companion script \src{checks/check.py}{check.py} verifies finite instances of the defect formulas, the witnesses of Theorem~\ref{thm:local}, generation by spin representations, the graph computations, and both compressions of \S\ref{sec:proj}.

\paragraph{Open questions.}
\begin{enumerate}
\item Is there a geometric construction of $q_T$ or $q_B$ at a very general point, even in the smallest case $\dim T=32$? For the spin family, \cite{split08} limits what specialization from other abelian families can achieve.
\item Can the tensor family be dispensed with for restricted unitary and symplectic factors, for instance by embedding several such factors in one larger group whose projector is assumed algebraic?
\item Classify domination of the powers of $A$ alone. The unresolved case is that of inexact unitary factors over CM fields of degree greater than two, where the available shifts form a sublattice determined by the centre of $\MT(A)$.
\item Determine the asymptotic ratio between least abelian degree and level. For exact factors it is $\sup_\ell\chi_f(\Gam,\ell)/\max_\sigma\ell(P_\sigma)$ with $\chi_f$ the fractional chromatic number; in general it is governed by a linear program over fillings.
\item Does a finite set of seeds, chosen independently of $E$, suffice for all CM extensions simultaneously?
\item Find a non-abelian source for $W_A(1)$ in Example~\ref{ex:six}, or for the analogous structure on some member of an explicit family.
\end{enumerate}

\section{Formalization and provenance}\label{sec:formal}

\subsection{What has been checked in Lean}

The \href{\repourl/tree/main/lean}{accompanying repository} contains a development in Lean~4 over Mathlib. Mathlib has no Hodge structures or Mumford--Tate groups, so the development begins with the combinatorial description of \S\S\ref{sec:setup} and~\ref{sec:profiles}: dominant weights, their widths at each place, fillings by admissible weights, and letters. The rules governing occurrence in tensor products, such as the one preceding \eqref{eq:defA}, are built into the definitions. Inside this model Theorems~\ref{thm:local}, \ref{thm:main} and~\ref{thm:fixed} are proved for arbitrary families drawn from the six classes of \S\ref{sec:setup} and for every lattice $\Lambda$ containing the root lattice. For perfect graphs we reuse an existing formalization of Lov\'asz's characterization \cite{Traverso} and add a weighted form of the replication lemma. No axioms beyond the three standard ones of Lean are used.

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.2\textwidth}>{\raggedright}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}\toprule
Result & Checked in Lean & Outside the model\\\midrule
Thm.~\ref{thm:proj} & The endgame of \S\ref{ssec:endgame} and the finite-centre corrections. & The families, specialization, reconstruction.\\
Lem.~\ref{lem:fusion} & The formula for $\Omega_Y$ and its compression for all $n$; the CM twists; the splitting $t=x+sy$. & The embeddings into $W_1,W_2$.\\
Lem.~\ref{lem:quartic}, \ref{lem:extreme} & Nonvanishing of the compression and the weight $z^4$; the normalization of the scalars $z_j$. & The structure of the spin representation.\\
Prop.~\ref{prop:nospec} & Properties (i)--(iv) of $\gamma$ and the cubic example. & Existence of the varieties.\\
Lem.~\ref{lem:occur}, \ref{lem:univ} & Arithmetic of shifts; replacing fractional shifts by bits; descent from $E'$. & The geometric steps.\\
Lem.~\ref{lem:assembly}, \ref{lem:double} & Both lemmas in full. & The model itself.\\
Thm.~\ref{thm:local}, Lem.~\ref{lem:boundary} & All six classes. & Occurrence rules in tensor products.\\
Thm.~\ref{thm:main}, \ref{thm:fixed} & Both directions, and the weighted reformulation. & Reduction through Lem.~\ref{lem:occur}, \ref{lem:univ}.\\
Cor.~\ref{cor:classes}, Ex.~\ref{ex:six}--\ref{ex:pair} & The criteria and the derived data of the examples. & Construction of the varieties; parity in Ex.~\ref{ex:five}.\\
Cor.~\ref{cor:five} & The global half of the proof. & The local half.\\
Props.~\ref{prop:nocm}--\ref{prop:dh} & The three criteria. & Which profiles occur on powers of $A$.\\
\S\ref{sec:seeds} & Finiteness of seeds via Gordan's lemma; the explicit seeds of Props.~\ref{prop:seeds1} and~\ref{prop:joint}. & Geometricity and consequences for supports.\\\bottomrule
\end{tabular}
\end{center}

Corollary~\ref{cor:ghc} and the geometric content of Proposition~\ref{prop:one} are not formalized. A \href{\repourl/blob/main/PROOF_MAP.md}{proof map} links each numbered item to its Lean declarations, and a \href{\repourl/blob/main/INPUTS.md}{list of inputs} records what the model assumes. Seven statements, among them Theorem~\ref{thm:main} for families of $A_1$ factors and Theorem~\ref{thm:local} in restricted type $A$, are also exposed as independent targets for Lean's Comparator.

The formalization led to one correction of an earlier draft. The necessity arguments in Theorems~\ref{thm:main} and~\ref{thm:fixed} had passed from $\chi(\Gam,\ell)>M$ to $\chi(\Gam,c\ell)>cM$ without justification. They now use indicator weights and Lov\'asz's characterization \cite{Lovasz2}. A few sentences elsewhere were made more explicit.

\subsection{Contributions and use of AI}

Aditya Bhattad supplied the source notes \cite{H07,gen08,split08}, set the direction of the project and requested its preparation for deposit. Those notes were written in January 2027 by AI research agents in a workspace he directed.

Grok~5, working as an agent in Grok Build, selected the specific questions, found and proved the results of this paper, searched the literature, wrote the text and the numerical checks, and designed and wrote the Lean formalization. No independent human verification of the proofs or of their correspondence with the Lean statements is claimed.

\end{document}